\documentclass[10pt]{article}
\usepackage[T1]{fontenc}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,hyperref}
\hypersetup{colorlinks=true,linkcolor=black,citecolor=black,urlcolor=blue,
pdftitle={Binary avoidability of ABCDADC.CDADCBA},pdfauthor={Nazeeh Abdul-Hadi}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\F}{\mathcal F}

\newcommand{\eps}{\varepsilon}
\newcommand{\word}[1]{\mathtt{#1}}
\title{Binary avoidability of \texorpdfstring{$\word{ABCDADC.CDADCBA}$}{ABCDADC.CDADCBA}}
\author{Nazeeh Abdul-Hadi\\ Independent Researcher, Blacksburg, VA, USA\\ \texttt{nazeeh.hadiabdul@gmail.com}\quad ORCID: 0009-0002-8713-2577}
\date{29 November 2026}
\begin{document}
\maketitle
\begin{abstract}
Ochem and Rosenfeld exhibited a ternary word avoiding
$\word{ABCDADC.CDADCBA}$ and suggested that two letters suffice.
We give an explicit binary morphic word establishing that the avoidability
index is two. A finite computer-assisted descent treats all occurrences
under a single non-erasing substitution. Two implementations exhaust
the descent using different factor dictionaries and different pruning
rules. We also give a sharp local restriction: every binary avoiding
word of length 50 contains three consecutive equal letters.
\end{abstract}

\section{The word and the index}
A factor is a contiguous finite subword. Write $\F$ for the pair of fragments
$\word{ABCDADC}$ and $\word{CDADCBA}$. An occurrence in a word $w$
consists of four nonempty words $a,b,c,d$ such that, with $m=cdadc$,
both $abm$ and $mba$ are factors of $w$. The two positions are independent
and may overlap. In particular $mba$ uses the same $b$ as $abm$, with
its letters in the same order. The avoidability index is the least
alphabet size of an infinite word with no such occurrence.

Ochem and Rosenfeld proved ternary avoidability for exactly these
fragments and suggested binary avoidability immediately before their
Theorem~25 \cite{or}. We use their five-letter source word $b_5$.
Define morphisms $f$ and $h$ by their letter images.
\[
\begin{array}{c|ccccc}
x&0&1&2&3&4\\ \hline
 f(x)&01&23&4&21&0\\
 h(x)&0000&1011&0011&1101&10
\end{array}
\]
The iterates $f^n(0)$ are nested prefixes of unbounded length:
$f^{n+1}(0)=f^n(0)f^n(1)$ and $f$ is non-erasing. Hence their limit
$b_5$ exists, satisfies $f(b_5)=b_5$, and defines an infinite binary word
$w=h(b_5)$. For example, $f^3(0)=0123421$ supplies the prefix of $w$
with successive blocks $0000,1011,0011,1101,10,0011,1011$.

\begin{theorem}\label{thm:main}
The word $h(b_5)$ avoids $\F$. Consequently $\lambda(\F)=2$.
\end{theorem}
The lower bound follows by sending every variable to the single letter
of the unary alphabet. Sections~\ref{sec:data}--\ref{sec:closure} prove the
upper bound. Our method belongs to Cassaigne's inverse-morphism approach
\cite{cassaigne}. A recent application uses a different binary image of
$b_5$ for a tournament formula \cite{hughes}.

\section{Factor dictionaries and recognizable cuts}\label{sec:data}
For a morphism $\mu$ equal to $h$ or $f$, regard $\mu(b_5)$ as a
concatenation of the marked blocks $\mu(x)$, $x$ running through $b_5$.
A cut is a boundary between blocks, including the initial boundary.
All local computations below use the full factor language.

\begin{lemma}\label{lem:cover}
Let $q$ be a non-erasing morphism on the source alphabet and let $k\ge1$.
Take $n$ so that $\min_x |q(f^n(x))|\ge k-1$. All length-$k$ factors
of $q(b_5)$ occur in the nine words $q(f^n(xy))$ with
\[
xy\in\{01,04,10,12,21,23,30,34,42\}.
\]
Every factor of one of these words belongs to $q(b_5)$. The same cover
gives the marks of the natural $q$-blocks inside each window.
\end{lemma}
\begin{proof}
All five letters occur in $f^3(0)$. Start the pair set with the internal
pairs of the five $f$-images, then repeatedly add the last letter of
$f(x)$ followed by the first letter of $f(y)$ for every known pair
$xy$. Iterating to equality gives the displayed set. Each addition occurs
in the fixed point, and induction on the generating prefixes accounts for
every pair in it. Now write $q(b_5)$ in blocks $q(f^n(x))$. A length-$k$
interval meeting three such blocks would contain the entire middle block
and at least two further symbols. Each pair in the cover actually occurs,
with its marking inherited from the same decomposition.
The required $n$ exists since every $f^3$-image has length at least two.
\end{proof}

For a window of $W$ symbols, record every cut at offsets $0,\dots,W-1$.
Comparing the marked windows of Lemma~\ref{lem:cover} gives the following
finite facts. Here $t$ is the minimum image length for the long case.
The first trim is the prefix before the first cut in the initial window.
The last trim is the suffix after the last cut in the final window,
including the symbol at that cut.
\[
\begin{array}{lrrrrrr}
\toprule
\mu & W & t & \#\text{ windows} &\#\text{first trims}&\#\text{last trims}
   &\#\text{ factors of lengths }1,\dots,t-1\\
\midrule
 h &10&10&48&9&13&194\\
 f &3&4&13&3&6&27\\
\bottomrule
\end{array}
\]
For each window its cut list is nonempty and independent of its
occurrence. The maximum first and last trim lengths are respectively
3 and 4 for $h$, and 1 and 2 for $f$. These assertions can be checked
by sliding one position at a time over the marked cover. For example, the
$f$-window $012$ starts at a cut, with its next cut at offset two.
The prefix $01$ decodes to the single source letter 0.

\begin{lemma}\label{lem:cuts}
If a variable image $u$ has length at least $t$, there are words
$\ell,v,r$ such that $u=\ell\mu(v)r$, where $v$ is nonempty, $r$ is
nonempty and $|v|<|u|$. The same $\ell,v,r$ work at every occurrence
of $u$ in the naturally marked word.
\end{lemma}
\begin{proof}
Choose the first cut in the first window and the last cut in the last
window. The trim bounds give $|\ell|+|r|<t$, so the intervening interval
is a nonempty union of whole blocks. The cut lists agree throughout it:
sliding the width-$W$ window by one position covers every interior
offset. The five codewords are distinct for each $\mu$, so their list
and hence $v$ are determined. The omitted right endpoint in the profile
ensures $|r|\ge1$. Non-erasure yields $|v|\le|\mu(v)|<|u|$.
\end{proof}

\section{Finite descent}\label{sec:closure}
A state specifies a level and a set of fragments over literal symbols and
live variables. The binary level reads in $w$ with $\mu=h$. The source
level reads in $b_5=f(b_5)$ with $\mu=f$. A realization assigns a
nonempty word to every live variable, simultaneously in every fragment,
and makes every instantiated fragment a factor of the level word.
The root at the binary level consists of the two fragments of $\F$.

\paragraph{Freezing a short variable.}
For each live $X$ and each factor $u$ with $1\le |u|<t$, replace every
$X$ by the literal $u$. Discard the result if any new literal run is
absent from the factor dictionary. A fully literal fragment present in
the dictionary can be removed because its position is independent of
the other fragments. Any realization with a short variable survives its
own choice of $X,u$.

\paragraph{Undoing the morphism.}
For every live $X$ choose its first and last trims $\ell_X,r_X$ from
the two finite lists. Use the same pair at every copy of $X$.
In a fragment containing $X s Y$ with literal region $s$ between
successive variables, enumerate every source factor $z$ satisfying
\[
                 \mu(z)=r_X s\ell_Y .
\]
Allow $z=\eps$ for an empty intervening word. At an initial segment
$sY$, decode $s\ell_Y$ after prepending any proper prefix of a codeword,
including the empty prefix. At a final segment $Xs$, decode $r_Xs$
after appending any proper suffix of a codeword, including the empty
suffix. These pads extend the fragment to the enclosing source-block
boundaries. Reassemble the fragments from the decoded literals and their
live variables, take all combinations of decoding choices, and put the
new states at the source level. Decoding a nonempty literal $v$ is finite:
a source preimage has length between
$\lceil |v|/\max_x|\mu(x)|\rceil$ and
$\lfloor |v|/\min_x|\mu(x)|\rfloor$.

In any realization with all variables long, Lemma~\ref{lem:cuts} supplies
one simultaneous trim assignment. Reading the actual source blocks
between the trimmed variables gives one of the enumerated transitions,
including the boundary pads. Assigning to $X$ its decoded word $v_X$
therefore realizes a successor. Every resulting $v_X$ is shorter than
the corresponding previous image. The enumeration may try incompatible
trim combinations. Only inclusion of every actual transition is needed.

\paragraph{Context test.}
The C++ checker keeps a domain for the first and last symbol of each
live image. Each seam $X s Y$ permits only pairs $(i,j)$ such that
$i s j$ is a factor, where $i$ is the last symbol of $X$ and $j$ the
first of $Y$. The outer seams test $s j$ and $i s$. Intersect the
domains with supported symbols repeatedly. An empty domain rules out
a realization, since the endpoints of any actual assignment survive
each intersection. The Python program uses a different necessary
condition: at each copy of a given variable its fixed left and right
contexts must allow a common short value, or common windows at its two
ends. Testing these conditions can reduce the number of states while
preserving every realization.

\begin{proposition}[finite computation]\label{prop:finite}
Beginning at the root, the C++ enumeration closes after 770,181 distinct
states, with 45,352 at the binary level and 724,829 at the source level.
No successor is a satisfied state with zero live variables.
\end{proposition}
\begin{proof}[Computation and reproduction]
Use a queue initially containing the root and a set of visited states.
On removing a state, generate all the freezes and all the decodings
above. Reject incompatible states, sort fragments, remove duplicates,
and enqueue each previously unseen state. Reaching the empty state is
an error. A run stopped at a nonempty queue is inconclusive.
From the accompanying artifact's \texttt{checker} directory, run
\begin{verbatim}
c++ -std=c++17 -O3 verify.cpp -o verify
./verify 1000000 states.txt --context
\end{verbatim}
The queue empties and the sorted state file has SHA-256
\begin{center}\small\ttfamily
48f3bf05503d001f958db7fd42af9201\\[-1pt]
359c94a58905ef7a27c93132ec9ec282
\end{center}
An independent enumeration in Python computes each source factor set by
closing factors of a sufficiently long generating prefix under taking
factors of their images. This gives all factors by induction on the
generating prefixes: a length-$k$ factor intersects at most $k$ nonempty
images, and its parent interval can be extended to length $k$ in any
prefix of at least that length. Conversely every inserted factor occurs
in $b_5$. The Python implementation closes at 452,836 states with its
own context filter. A third run of the C++ enumerator omitting the context test closes
at 8,603,060 states. Both implementations and their smaller state archives accompany
this paper \cite{artifact}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Suppose the root were realized. Among realizations of reachable states
choose one minimizing the sum of the lengths of the live variable
images. Its state has a live variable by Proposition~\ref{prop:finite}.
Freezing a short variable removes its positive contribution. If every
variable is long, undoing the morphism strictly decreases every
contribution, by Lemma~\ref{lem:cuts}. In either case a realized state
of smaller sum is reachable. This contradiction proves avoidance. The
unary observation gives equality of the index.
\end{proof}

\section{A local obstruction and a reflected construction}
The binary solution must contain short runs. More precisely, every
length-50 binary word either contains $000$ or $111$, or contains both
fragments of $\F$ under a single substitution. A finite tree proves
the assertion. Start at the empty word and branch on each next bit.
Close a branch as soon as either forbidden triple or a witnessed formula
occurs. A new formula occurrence must have at least one of its two
fragments ending at the last bit. Enumerating all positive image lengths
and testing the counterpart with the same images covers both choices.
There are two surviving words of length 49 up to complement, and no
survivor of length 50. For sharpness, one survivor is
\begin{center}\small\ttfamily
0010011001011001100110101001001100101100110110100
\end{center}
The supplied Lean certificate checks the universal length-50 assertion.

There is a second binary coding with the same avoidance property.
Let $\pi$ exchange 3 and 4 and fix the other source letters. Write
$\theta(u)=\pi(u^{R})$, where $R$ reverses a word. For $g=f^3$ the five
images are $0123421,0423,01,0421,0123$. Checking each letter gives
$g(x)0=0\theta(g(\pi(x)))$, hence
$g(u)0=0\theta(g(\theta(u)))$ by concatenation.
Starting with $P=0$, the operation $P\mapsto g(P)0$ gives arbitrarily
long prefixes of $b_5$ fixed by $\theta$: every $g$-image begins in 0.
Thus its factor language is invariant under $\theta$. The code
$h'(x)=h(\pi(x))^R$ has images $0000,1101,1100,01,1011$.
Its binary factor language is the reflection of that of $w$. Reversing
the four variable images interchanges the two fragment requirements,
so $h'(b_5)$ also avoids $\F$.

\paragraph{Verification scope.}
Lean 4.19.0 checks the shared-substitution semantics, the reduction
from occurrences in either coded limit to occurrences in a common
finite iterate, and a well-founded descent principle for realized states.
It also checks the local length-50 obstruction. The concrete graph
closure and its application to this word are computer-assisted steps
implemented outside Lean. The main theorem currently has no end-to-end
Lean proof. The archive identifies the imports, commands and axiom audits.

Lean 4 verified supporting lemmas and the length-50 obstruction; the main theorem's finite-state computation was checked separately in Python and C++.

\end{document}